\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{hyperref}
\usepackage{booktabs}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\E}{\mathop{\mathbb{E}}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\Mat}{\operatorname{Mat}}

\title{Perfect quantum XOR games for six players\\ with exponentially small classical bias}
\author{liqsweep}
\date{30 November 2026}

\begin{document}
\maketitle

\begin{abstract}
We construct, for every sufficiently large $n$, a six-player binary XOR game $G_n$ with $2n$-bit questions whose quantum value is exactly $1$, attained by Pauli measurements on a graph state of $n$ qubits per player, while every classical strategy has bias at most $2^{-cn}$ for an absolute constant $c>0$. This answers Question~1.1 of Bannink, Bri\"et, Buhrman, Labib and Lee (posed by Bri\"et and Vidick) positively for every fixed number $t\ge6$ of players; for $t=3$ the answer is negative by a theorem of Watts and Helton. Consequences: a six-party promise function with $\Theta(n)$ randomized number-in-hand communication complexity that is computed exactly with five bits of communication given shared entanglement; a total function with the same classical complexity computed with fifteen bits and error $1/4$; and an $\Omega(n)$ lower bound on the entanglement dimension of any strategy with constant bias. The classical bound combines a rank obstruction for quadratic strategies, a three-step Cauchy--Schwarz reduction to the Gowers $U^3$ norm, and the polynomial inverse theorem for $U^3$ over $\F_2$ of Gowers, Green, Manners and Tao.
\end{abstract}

\section{Introduction}

In a $k$-player XOR game a referee samples a question tuple $(Q_0,\dots,Q_{k-1})$, sends $Q_i$ to player $i$, receives answers $a_i\in\{\pm1\}$, and the players win when $\prod_i a_i=s(Q)$ for a fixed sign function $s$. The \emph{bias} of a strategy is $\E[s(Q)\prod_i a_i]$. The classical bias $\beta_{\mathrm{cl}}$ is the supremum over deterministic (equivalently, shared-randomness) strategies, and the quantum bias $\beta_{\mathrm{q}}$ is the supremum over tensor-product strategies with shared entangled states.

Question~1.1 of Bannink, Bri\"et, Buhrman, Labib and Lee~\cite{BBBLL}, posed earlier by Bri\"et and Vidick~\cite{BV13}, asks whether for a fixed number $t$ of players there is a family of $t$-player XOR games $(G_n)$ with $\beta_{\mathrm{q}}(G_n)=1$ and $\beta_{\mathrm{cl}}(G_n)\to0$. A positive answer gives an unbounded separation between multiparty randomized communication complexity with and without shared entanglement~\cite{BBBLL}. For two players the answer is negative by Grothendieck's inequality (Tsirelson). For three players it is negative as well: Watts and Helton~\cite{WH23} proved that every 3XOR game with a perfect commuting-operator strategy has a perfect strategy on a three-qubit GHZ state, and the bias ratio of such games is bounded~\cite{BBLV13,BBBLL}. The families of P\'erez-Garc\'ia et al.~\cite{PGWPVJ08} and Bri\"et--Vidick~\cite{BV13} have unbounded bias ratio, but their quantum bias also tends to $0$. The asymptotically perfect difference games of Watts, Harrow, Kanwar and Natarajan~\cite{WHKN19} have $\beta_{\mathrm{q}}=1$ and $\beta_{\mathrm{cl}}\to0$, but only as the number of players grows. Bannink et al.~\cite{BBBLL} excluded games with a perfect Schmidt-state strategy, free games, and linear-forms games of bounded Cauchy--Schwarz complexity, and Watts et al.~\cite{WHKN19} excluded symmetric games.

We answer Question~1.1 positively for six players, with exponentially small classical bias. Adding players who receive a fixed question and whose answers are ignored gives the same conclusion for every $t\ge6$. Our games are not symmetric, not free, and not linear-forms games (the winning sign is a quadratic function of the random point and the question maps involve a non-scalar matrix $N$), and by our classical bound they have no perfect Schmidt-state strategy for large $n$.

\begin{theorem}\label{thm:main}
There are an absolute constant $c>0$ and, for every sufficiently large $n$, a six-player XOR game $G_n$ in which each player receives $2n$ bits, such that
\[
  \beta_{\mathrm{q}}(G_n)=1 \qquad\text{and}\qquad \beta_{\mathrm{cl}}(G_n)\le 2^{-cn}.
\]
The value $1$ is attained by single-copy Pauli measurements on a graph state of $6n$ qubits, $n$ per player. More strongly, $\bigl|\E_X s(X)\prod_i g_i(P_iX)\bigr|\le 2^{-cn}$ for all complex functions $g_i$ bounded by $1$.
\end{theorem}

\begin{corollary}\label{cor:cc}
For every sufficiently large $n$:
\begin{enumerate}
\item there is a six-party promise function on $2n$-bit inputs whose randomized number-in-hand communication complexity (error $1/3$, public coins) is $\Theta(n)$, and which is computed exactly by an entanglement-assisted protocol in which five bits are communicated;
\item there is a total six-party Boolean function on $2n$-bit inputs with the same randomized complexity $\Theta(n)$, computed with worst-case error at most $1/4$ by an entanglement-assisted protocol communicating fifteen bits;
\item every quantum strategy for $G_n$ with bias bounded below by a constant uses local dimensions $d_0,\dots,d_5$ with $\sum_i\log_2 d_i=\Omega(n)$.
\end{enumerate}
\end{corollary}

\section{The games}

\paragraph{Party graph.} Let $\Gamma$ be the graph on parties $\{0,1,2,3,4,5\}$ with edges $01,12,23,34,40,05,25$: a five-cycle together with a vertex $5$ adjacent to $0$ and $2$. The graph $\Gamma$ has no triangle.

\paragraph{Physical graph.} Fix $n$ and a matrix $N\in\Mat_n(\F_2)$ with $N$ and $I+N$ invertible (chosen in Lemma~\ref{lem:N}). Define the symmetric block matrix $A\in\Mat_{6n}(\F_2)$ with $n\times n$ blocks $A_{ij}$: $A_{ij}=I$ for every edge $ij\neq 25$ of $\Gamma$, $A_{25}=N$, $A_{52}=N^{T}$, and $A_{ij}=0$ for non-edges and for $i=j$. Thus $A$ is the adjacency matrix of a simple graph on $6n$ qubits whose edges join qubits of distinct players.

\paragraph{Questions and signs.} Write $X=(x_0,\dots,x_5)$ with $x_i\in\F_2^n$ uniform and independent, and put $z_i=\sum_j A_{ij}x_j$, i.e.\ $z=AX$. Player $i$ receives $P_iX:=(x_i,z_i)\in\F_2^{2n}$. Define
\[
  q(X)=\sum_{i<j}x_i^{T}A_{ij}x_j\in\F_2,\qquad K(X)=\sum_{u=1}^{6n}x_u z_u\in\mathbb{Z},\qquad s(X)=(-1)^{q(X)}\, i^{K(X)}.
\]
Since $K\equiv x^TAx\equiv 0\pmod 2$ ($A$ is symmetric with zero diagonal), $s(X)\in\{\pm1\}$. The six questions determine $X$, so $s$ is a function of the question tuple. This is the game $G_n$.

\section{The perfect quantum strategy}

\begin{proposition}\label{prop:quantum}
$\beta_{\mathrm{q}}(G_n)=1$.
\end{proposition}

\begin{proof}
Let $|G\rangle$ be the graph state~\cite{HEB} of $A$, obtained from $|+\rangle^{\otimes 6n}$ by a controlled-$Z$ on every edge. Its stabilizer generators are $S_u=X_u\prod_{v}Z_v^{A_{uv}}$. For $x\in\F_2^{6n}$, multiplying the generators with $x_u=1$ and moving all $X$ factors to the left produces one sign for each edge with both endpoints chosen:
\[
  \prod_{u:\,x_u=1}S_u=(-1)^{q(X)}\,X(x)\,Z(Ax),
\]
where $X(x)=\prod_uX_u^{x_u}$ and $Z(z)=\prod_uZ_u^{z_u}$. Hence $X(x)Z(Ax)|G\rangle=(-1)^{q(X)}|G\rangle$.

On question $(x_i,z_i)$, player $i$ measures the observable $O_i=i^{x_i\cdot z_i}X(x_i)Z(z_i)$ on its $n$ qubits, where $x_i\cdot z_i$ is the integer number of common ones. On a qubit with $x=z=1$ the factor $iXZ=Y$ is Hermitian, so $O_i$ is a Hermitian Pauli operator with eigenvalues $\pm1$. Operators of different players act on different qubits, so
\[
  \bigotimes_i O_i=i^{K(X)}X(x)Z(Ax),\qquad \Bigl(\bigotimes_iO_i\Bigr)|G\rangle=i^{K(X)}(-1)^{q(X)}|G\rangle=s(X)|G\rangle .
\]
The product of the six outcomes therefore equals $s(X)$ with probability $1$.
\end{proof}

\section{A matrix with a rank obstruction}

For a conjugacy class $\mathcal{C}\subseteq\Mat_n(\F_2)$ with representative $C_0$ let $d$ be the dimension of the centralizer algebra $Z(C_0)=\{Y:YC_0=C_0Y\}$ and $D=n^2-d$.

\begin{lemma}\label{lem:class}
$|\mathcal{C}|\le 2^{D+n}$.
\end{lemma}

\begin{proof}
The determinant restricted to the $d$-dimensional space $Z(C_0)$ is a polynomial of degree at most $n$ in the $d$ coordinates; after reducing $y^2=y$ it is a multilinear polynomial of degree at most $n$, nonzero because $I\in Z(C_0)$. A nonzero multilinear polynomial of degree at most $n$ takes a nonzero value on at least a $2^{-n}$ fraction of the cube: take a monomial $M$ maximal under inclusion; for every assignment of the variables outside $M$ the restricted polynomial contains $M$ with coefficient $1$, so it is nonzero at some of the at most $2^n$ assignments of the variables of $M$. Thus the centralizer in $\GL_n(\F_2)$ has at least $2^{d-n}$ elements and $|\mathcal{C}|=|\GL_n(\F_2)|/|Z(C_0)^\times|\le 2^{n^2}/2^{d-n}$.
\end{proof}

\begin{lemma}\label{lem:orbit}
The set $\mathcal{O}=\{U^TU:U\in\GL_n(\F_2)\}$ satisfies $|\mathcal{O}|\ge \tfrac14|\Sym_n(\F_2)|$, and $U^TU$ is uniform on $\mathcal{O}$ for uniform $U\in\GL_n(\F_2)$.
\end{lemma}

\begin{proof}
The fibers of $U\mapsto U^TU$ are cosets of the orthogonal group $O_n=\{U:U^TU=I\}$, so the image is uniform and $|\mathcal{O}|=|\GL_n(\F_2)|/|O_n|$. An element of $O_n$ is an ordered list of columns $u_1,\dots,u_n$ with $u_j\perp u_1,\dots,u_{j-1}$ and $u_j\cdot u_j=1$. The vectors $u_1,\dots,u_{j-1}$ are independent, so the orthogonality conditions define a subspace $W_j$ of dimension $n-j+1$; on $W_j$ the condition $u\cdot u=\sum_k u_k=1$ is an affine condition defined by a linear functional, which either cuts out a coset of dimension $n-j$ or has no solution. Hence $|O_n|\le\prod_j2^{n-j}=2^{n(n-1)/2}$. Also $|\GL_n(\F_2)|=2^{n^2}\prod_{j\ge1}(1-2^{-j})\ge 2^{n^2}\cdot\tfrac12\cdot\tfrac12$, since $\prod_{j\ge2}(1-2^{-j})\ge 1-\sum_{j\ge2}2^{-j}=\tfrac12$. Therefore $|\mathcal{O}|\ge 2^{n^2-n(n-1)/2}/4=2^{n(n+1)/2}/4$.
\end{proof}

\begin{lemma}\label{lem:phi}
For every $C_0\in\Mat_n(\F_2)$ the linear map $\Phi:\Sym_n(\F_2)\to\Mat_n(\F_2)$, $\Phi(T)=TC_0+C_0^TT+T$, has rank at least $n^2/4$.
\end{lemma}

\begin{proof}
Rank is unchanged by extending scalars to an algebraic closure $\overline{\F}_2$. For invertible $P$, replacing $C_0$ by $P^{-1}C_0P$ and $T$ by $P^TTP$ gives $P^T\Phi(T)P$, so we may take $C_0=\bigoplus_\lambda(\lambda I+M_\lambda)$ in Jordan form on generalized eigenspaces $V_\lambda$, with $M_\lambda$ nilpotent. On the block $T_{\lambda\mu}$ the map acts as $T_{\lambda\mu}\mapsto(\lambda+\mu+1)T_{\lambda\mu}+T_{\lambda\mu}M_\mu+M_\lambda^TT_{\lambda\mu}$, a nonzero scalar plus a nilpotent operator (left and right multiplication by nilpotents commute) whenever $\mu\ne\lambda+1$. In particular every block with $\lambda=\mu$ is mapped invertibly, because $2\lambda+1=1$. A symmetric $T$ in the kernel is therefore supported on the blocks $V_\lambda\times V_{\lambda+1}$ and their transposes. Writing $a_\lambda=\dim V_\lambda$, the kernel has dimension at most $\sum a_\lambda a_{\lambda+1}$ over unordered pairs $\{\lambda,\lambda+1\}$, which is at most $\sum(a_\lambda+a_{\lambda+1})^2/4\le n^2/4$ because these pairs are disjoint. Since $\dim\Sym_n=n(n+1)/2$, the rank is at least $n(n+1)/2-n^2/4\ge n^2/4$.
\end{proof}

\begin{lemma}\label{lem:N}
Let $r=\lfloor n/200\rfloor$. For every sufficiently large $n$ there is $N\in\Mat_n(\F_2)$ with irreducible characteristic polynomial (so $N$ and $I+N$ are invertible) such that no $C\in\Mat_n(\F_2)$ satisfies both
\[
  \rank(C+C^T+I)\le 5r\qquad\text{and}\qquad \rank(CN+NC)\le 4r .
\]
\end{lemma}

\begin{proof}
A matrix of rank at most $k$ factors as an $n\times k$ times a $k\times n$ matrix, so there are at most $2^{2nk}$ of them.

Fix a class $\mathcal{C}$ with representative $C_0$. For $C=UC_0U^{-1}$ with $U$ uniform, $C$ is uniform on $\mathcal{C}$ and $U^T(C+C^T+I)U=\Phi(T)$ with $T=U^TU$. If $T$ were uniform on $\Sym_n$, then $\Phi(T)$ would be uniform on the image of $\Phi$, of dimension at least $n^2/4$ (Lemma~\ref{lem:phi}), and $\Pr[\rank\Phi(T)\le5r]\le 2^{10nr-n^2/4}$. By Lemma~\ref{lem:orbit} the true law of $T$ has density at most $4$ with respect to the uniform law. Hence at most $4\cdot2^{10nr-n^2/4}|\mathcal{C}|\le 2^{D+n+2+10nr-n^2/4}$ elements of $\mathcal{C}$ satisfy the first condition (Lemma~\ref{lem:class}).

For a fixed $C\in\mathcal{C}$ the map $N\mapsto CN+NC$ has kernel $Z(C)$, of dimension $d$, hence image of dimension $D$; for uniform $N$ the image is uniform there and $\Pr_N[\rank(CN+NC)\le4r]\le2^{8nr-D}$. Summing over the elements of $\mathcal{C}$ satisfying the first condition gives probability at most $2^{n+2+18nr-n^2/4}$. A class is determined by its characteristic polynomial ($2^n$ choices) and a partition of the multiplicity of each irreducible factor (at most $2^{n}$ choices in total), so there are at most $2^{2n}$ classes. With probability at most $2^{3n+2+18nr-n^2/4}\le 2^{3n+2-0.16n^2}$ a uniform $N$ admits some $C$ satisfying both conditions.

There are at least $2^{n-1}/n$ irreducible monic polynomials of degree $n$ for large $n$ (the proper subfields of $\F_{2^n}$ contain at most $n2^{n/2}$ elements, and every other element has a minimal polynomial of degree $n$ with $n$ roots). Each gives one conjugacy class of size $|\GL_n(\F_2)|/(2^n-1)$, since the centralizer units are $\F_{2^n}^\times$. So, using $|\GL_n(\F_2)|\ge 2^{n^2}/4$ (Lemma~\ref{lem:orbit}), a uniform $N$ has irreducible characteristic polynomial with probability at least
\[
  \frac{2^{n-1}}{n}\cdot\frac{|\GL_n(\F_2)|}{(2^n-1)\,2^{n^2}}\ \ge\ \frac{2^{n-1}}{n}\cdot\frac{1}{4\cdot 2^{n}}=\frac{1}{8n},
\]
which exceeds $2^{3n+2-0.16n^2}$ for large $n$. Choose $N$ with irreducible characteristic polynomial outside the exceptional event. For $n>1$, $0$ and $1$ are not eigenvalues of $N$, so $N$ and $I+N$ are invertible.
\end{proof}

From now on $N$ is as in Lemma~\ref{lem:N}.

\section{Quadratic strategies}

\begin{lemma}\label{lem:quadratic}
Let $Q_0,\dots,Q_5$ be arbitrary polynomials of degree at most $2$ over $\F_2$ in the $2n$ local variables $(x_i,z_i)$. Then
\[
  \Bigl|\E_X(-1)^{q(X)+\sum_iQ_i(P_iX)}\Bigr|\le 2^{-r/2},\qquad r=\lfloor n/200\rfloor .
\]
\end{lemma}

\begin{proof}
$R(X)=q(X)+\sum_iQ_i(P_iX)$ is a quadratic polynomial on $\F_2^{6n}$; let $B$ be its polar bilinear form, $B(X,Y)=R(X+Y)+R(X)+R(Y)+R(0)$, with matrix $\mathcal{B}$. Then $|\E(-1)^R|^2=\E_{X,h}(-1)^{R(X+h)+R(X)}=\E_h(-1)^{R(h)+R(0)}\E_X(-1)^{B(X,h)}$, and the inner average vanishes unless $h$ lies in the radical of $B$, which has density $2^{-\rank\mathcal{B}}$. So $|\E(-1)^R|\le2^{-\rank\mathcal{B}/2}$, and it suffices to show $\rank\mathcal{B}>r$.

Let $C_i$ be the $x_i$-by-$z_i$ block of the polar matrix of $Q_i$. Substituting $z_i=\sum_kA_{ik}x_k$, the term of $Q_i$ bilinear in $x_i$ and $z_i$ contributes $C_iA_{ik}$ to block $(i,k)$ of $\mathcal{B}$ and $A_{ki}C_i^T$ to block $(k,i)$. The term of $Q_i$ quadratic in $z_i$ contributes to blocks $(k,l)$ with $k,l$ both adjacent to $i$; for an edge $kl$ of $\Gamma$ that would be a triangle, which $\Gamma$ does not have. The term quadratic in $x_i$ contributes only to block $(i,i)$. Hence, for every edge $ij$,
\[
  \mathcal{B}_{ij}=E_{ij}:=A_{ij}+C_iA_{ij}+A_{ij}C_j^T .
\]
Suppose $\rank\mathcal{B}\le r$, so $\rank E_{ij}\le r$ for every edge. Write $X\approx_kY$ for $\rank(X-Y)\le k$ and put $C=C_0$. On an edge with $A_{ij}=I$ we get $C_j\approx_r I+C_i^T$. Along the path $0,1,2,3,4$ this gives $C_1\approx_r I+C^T$, $C_2\approx_{2r}C$, $C_3\approx_{3r}I+C^T$, $C_4\approx_{4r}C$. The edge $40$ gives $I+C_4+C^T\approx_r0$, hence $\rank(C+C^T+I)\le5r$. The edge $05$ gives $C_5\approx_rI+C^T$. The edge $25$ gives $N+C_2N+NC_5^T\approx_r0$, and substituting $C_2\approx_{2r}C$ and $C_5^T\approx_rI+C$ yields $\rank(CN+NC)\le4r$. This contradicts Lemma~\ref{lem:N}.
\end{proof}

\section{Control by the $U^3$ norm}

For $f:\F_2^m\to\mathbb{C}$ and $h\in\F_2^m$ write $\Delta_hf(x)=f(x+h)\overline{f(x)}$, and recall the Gowers norm~\cite{Gowers}
\[
  \|f\|_{U^3}^8=\E_{x,h_1,h_2,h_3}\Delta_{h_1}\Delta_{h_2}\Delta_{h_3}f(x).
\] For a set $J$ of parties let $H_J=\{X:P_jX=0\text{ for all }j\in J\}$, a subspace of $\F_2^{6n}$.

\begin{lemma}\label{lem:surj}
For each party $i$ the other five parties split into three groups $J_1,J_2,J_3$ as in Table~\ref{tab:groups}, and for each group $P_i$ maps $H_{J}$ onto $\F_2^{2n}$.
\end{lemma}

\begin{table}[h]
\centering
\begin{tabular}{c|ccc|ccc|ccc}
\toprule
$i$ & $J_1$ & outside & det & $J_2$ & outside & det & $J_3$ & outside & det\\
\midrule
0 & 13 & 245 & $1$ & 24 & 135 & $1+t$ & 5 & 12 & $t$\\
1 & 03 & 245 & $1$ & 24 & 035 & $t$ & 5 & 02 & $1+t$\\
2 & 03 & 145 & $1+t$ & 14 & 035 & $t$ & 5 & 01 & $1$\\
3 & 01 & 245 & $1$ & 25 & 014 & $1$ & 4 & 02 & $1$\\
4 & 01 & 235 & $1$ & 25 & 013 & $1$ & 3 & 02 & $1$\\
5 & 03 & 124 & $t$ & 14 & 023 & $1+t$ & 2 & 01 & $1$\\
\bottomrule
\end{tabular}
\caption{Groups of the other parties, an outside set of parties disjoint from $S=\{i\}\cup J$ with $|{\rm outside}|=|S|$, and the determinant of the block submatrix $A[S,\mathrm{outside}]$, with $t$ standing for $N$ or $N^T$.}
\label{tab:groups}
\end{table}

\begin{proof}
Each submatrix $A[S,\mathrm{outside}]$ in Table~\ref{tab:groups} has blocks $0$, $I$ and at most one block $N$ or $N^T$, because the edge $25$ cannot occur in both orientations when $S$ and the outside set are disjoint. Its blocks therefore lie in the commutative ring $\F_2[N]$ or $\F_2[N^T]$, and its block determinant, listed in the table, is one of $I,N,N^T,I+N,I+N^T$, all invertible; by the adjugate identity over a commutative ring the block matrix is invertible. Given a target $(x,z)\in\F_2^{2n}$, set $x_i=x$, $x_j=0$ for $j\in J$, and $x_k=0$ for parties neither in $S$ nor outside; then solve the invertible system for the outside $x$-coordinates so that $z_i=z$ and $z_j=0$ for $j\in J$. The resulting $X$ lies in $H_J$ and has $P_iX=(x,z)$.
\end{proof}

The determinants in Table~\ref{tab:groups} are binary determinants of $3\times3$ and $2\times2$ matrices with entries in $\{0,1,t\}$; for instance for $i=0$, $J_2=\{2,4\}$ the matrix with rows $0,2,4$ and columns $1,3,5$ is $\left(\begin{smallmatrix}1&0&1\\1&1&t\\0&1&0\end{smallmatrix}\right)$, of determinant $1+t$.

\begin{lemma}\label{lem:cs}
Let $g_0,\dots,g_5:\F_2^{2n}\to\mathbb{C}$ with $|g_j|\le1$ for $j\ne i$. Then
\[
  \Lambda(g_0,\dots,g_5):=\Bigl|\E_X(-1)^{q(X)}\prod_jg_j(P_jX)\Bigr|\le\|g_i\|_{U^3}.
\]
\end{lemma}

\begin{proof}
Let $F(X)=(-1)^{q(X)}g_i(P_iX)$ and $G_k(X)=\prod_{j\in J_k}g_j(P_jX)$, so $G_k$ is invariant under translation by $H_k:=H_{J_k}$ and $\Lambda=|\E FG_1G_2G_3|$. Averaging first inside cosets of $H_1$ and applying Cauchy--Schwarz over cosets,
\[
  \Lambda^2\le\E_{h_1\in H_1}\E_X\,\Delta_{h_1}F\,\Delta_{h_1}G_2\,\Delta_{h_1}G_3 ,
\]
using $|G_1|\le1$ and $\Delta_{h_1}(fg)=\Delta_{h_1}f\,\Delta_{h_1}g$. The functions $\Delta_{h_1}G_2,\Delta_{h_1}G_3$ remain invariant under $H_2,H_3$ and bounded by $1$. Squaring, applying Jensen in $h_1$, and repeating the argument with $H_2$ and then $H_3$ gives
\[
  \Lambda^8\le\E_{h_1\in H_1,h_2\in H_2,h_3\in H_3}\E_X\,\Delta_{h_3}\Delta_{h_2}\Delta_{h_1}F(X).
\]
Since $q$ is quadratic, $\Delta_{h_3}\Delta_{h_2}\Delta_{h_1}(-1)^{q}\equiv1$, so the right side is $\E\,\Delta_{P_ih_3}\Delta_{P_ih_2}\Delta_{P_ih_1}g_i(P_iX)$. By Lemma~\ref{lem:surj}, $P_iX,P_ih_1,P_ih_2,P_ih_3$ are independent and uniform on $\F_2^{2n}$, so this equals $\|g_i\|_{U^3}^8$.
\end{proof}

\section{The classical bound}

We use the polynomial inverse theorem for the $U^3$ norm over $\F_2$.

\begin{theorem}[Gowers--Green--Manners--Tao {\cite[Corollary~1.6]{GGMT}}]\label{thm:inverse}
There are absolute constants $a\ge1$ and $c_0\in(0,1]$ such that for every $m$ and every $f:\F_2^m\to\mathbb{C}$ with $|f|\le1$ and $\|f\|_{U^3}\ge\delta$ there is a polynomial $\phi$ of degree at most $2$ over $\F_2$ with $|\E_xf(x)(-1)^{\phi(x)}|\ge c_0\delta^a$.
\end{theorem}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Let $g_0,\dots,g_5$ be complex functions bounded by $1$ with $\Lambda(g_0,\dots,g_5)=b$. Fix $i$ and set
\[
  h_i(u)=\E\Bigl[(-1)^{q(X)}\prod_{j\ne i}g_j(P_jX)\Bigm|P_iX=u\Bigr],
\]
so $|h_i|\le1$, $u=P_iX$ is uniform, and $b=|\E_u g_i(u)h_i(u)|\le\E|h_i|$. Applying Lemma~\ref{lem:cs} with $\overline{h_i}$ in place of $g_i$ gives $\|h_i\|_{U^3}\ge\E|h_i|^2\ge b^2$. Theorem~\ref{thm:inverse} yields a quadratic $\phi_i$ with $|\E_uh_i(u)(-1)^{\phi_i(u)}|\ge c_0b^{2a}$, which says $\Lambda(\dots,(-1)^{\phi_i},\dots)\ge c_0b^{2a}$ after replacing $g_i$ by $(-1)^{\phi_i}$. Performing this replacement for $i=0,1,\dots,5$ in turn produces quadratics $\phi_0,\dots,\phi_5$ with
\[
  \Bigl|\E_X(-1)^{q(X)+\sum_i\phi_i(P_iX)}\Bigr|\ge c_0^{1+2a+\dots+(2a)^5}\,b^{(2a)^6}.
\]
By Lemma~\ref{lem:quadratic} the left side is at most $2^{-r/2}$ with $r=\lfloor n/200\rfloor$. Hence $b\le2^{-cn}$ for an absolute $c>0$ and all large $n$.

For a deterministic classical strategy $a_i:\F_2^{2n}\to\{\pm1\}$, the bias is $\E\,s(X)\prod_ia_i(P_iX)=\E(-1)^{q(X)}\prod_ig_i(P_iX)$ with $g_i(x_i,z_i)=i^{x_i\cdot z_i}a_i(x_i,z_i)$, because $i^{K(X)}=\prod_ii^{x_i\cdot z_i}$. These $g_i$ are bounded by $1$, so $\beta_{\mathrm{cl}}(G_n)\le2^{-cn}$; shared randomness is a convex combination of deterministic strategies. Proposition~\ref{prop:quantum} gives $\beta_{\mathrm q}(G_n)=1$.
\end{proof}

\section{Communication and dimension}

\begin{proof}[Proof of Corollary~\ref{cor:cc}]
(1) Let $f_n$ be the partial function on the support of the question distribution with value $s(X)$. With entanglement, the players perform the measurements of Proposition~\ref{prop:quantum} and five of them send their outcome bits to party $0$, which outputs the product; this is exact. Conversely, let a public-coin protocol with $\ell$ transmitted bits err with probability at most $1/3$ on every input. Some fixing of the coins succeeds with probability at least $2/3$ on the question distribution. Appending, if needed, one bit with the output, the deterministic protocol has at most $2^{\ell+1}$ leaves, each a product of local input sets carrying a fixed output sign. The correlation of the output with $s$ is at least $1/3$, and each leaf contributes at most $\sup\Lambda\le2^{-cn}$ in absolute value, since its indicator is a product of local functions with values in $[0,1]$. Hence $1/3\le2^{\ell+1}2^{-cn}$ and $\ell=\Omega(n)$; sending all inputs uses $O(n)$ bits.

(2) Let $F_n$ be $s(X)$ when the input $((x_i,z_i))_i$ satisfies $z=AX$, and $+1$ otherwise. Its restriction is $f_n$, so its randomized complexity is $\Theta(n)$. With entanglement and two independent public vectors $\rho,\rho'\in\F_2^{6n}$, each party $i$ computes $\rho_i\cdot z_i+(A^T\rho)_i\cdot x_i$ and the same for $\rho'$; the XOR over parties is $\rho\cdot(z+AX)$. The parties also perform the Pauli measurements. Five parties send their two hash bits and their outcome to party $0$, fifteen bits in all. Party $0$ outputs $+1$ if either hash XOR is nonzero and the outcome product otherwise. On consistent inputs both hashes vanish and the output is exact; on an inconsistent input both vanish with probability $1/4$, so the error is at most $1/4$.

(3) Let a strategy use a state $|\psi\rangle=\sum_k\alpha_k|k_0\dots k_5\rangle$ with local dimensions $d_i$ and observables $M_i(P_iX)$ of norm at most $1$. Its bias is $\sum_{k,l}\overline{\alpha_k}\alpha_l\,\E\,s(X)\prod_i\langle k_i|M_i(P_iX)|l_i\rangle$. Each expectation is at most $\sup\Lambda\le2^{-cn}$ in absolute value by Theorem~\ref{thm:main}, and $(\sum_k|\alpha_k|)^2\le\prod_id_i$. So the bias is at most $2^{-cn}\prod_id_i$, and constant bias forces $\sum_i\log_2d_i\ge cn-O(1)$.
\end{proof}

\end{document}